\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\V}{\mathcal V}
\newcommand{\HH}{\mathcal H}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{Spectral measures of finite Fourier sections\\of the Weil form}
\author{Kyle Cain}
\hypersetup{
 pdftitle={Spectral measures of finite Fourier sections of the Weil form},
 pdfauthor={Kyle Cain},
 pdfsubject={Preprint, DOI 10.5281/zenodo.25942411, AGPL-3.0-or-later}
}
\date{\small\href{https://doi.org/10.5281/zenodo.25942411}{doi:10.5281/zenodo.25942411}\\[3pt]
\small Copyright 2027 Kyle Cain.
\href{https://www.gnu.org/licenses/agpl-3.0.html}{GNU AGPL v3 or later (AGPL-3.0-or-later).}}

\begin{document}
\maketitle

\begin{abstract}
We subtract the least eigenvalue from each finite Fourier section
of Weil's quadratic form and take the quotient by the full nullspace
of the shifted matrix. Compressed differentiation on the image of
the subspace of functions vanishing at the endpoints gives a quadrature measure with simple
nodes. We identify the endpoint correction in the quadrature formula.
On a fixed interval the measures converge vaguely to the unique
positive Radon measure representing the form shifted by its spectral
minimum. This conclusion is unconditional. Assuming the Riemann
hypothesis, we also prove vague convergence to the counting measure
of the nontrivial zero ordinates as $[-H,H]$ expands with Fourier
cutoff $N\ge H^2$. The total mass in a bounded open interval isolating
one ordinate, with neither endpoint a zero ordinate, converges to its
multiplicity.
\end{abstract}

\section{Introduction}

Connes and Consani studied the small eigenvalues of the Weil quadratic
form restricted to a bounded interval \cite{CC}. In their subsequent
construction of a perturbation of the differentiation operator, Connes,
Consani, and Moscovici \cite[Theorem~1.1]{CCM} assume that the lowest
eigenvalue of a finite Fourier section is simple and that a
corresponding even eigenvector can be normalized by evaluation at the
endpoints. A natural question is what remains true if the lowest
eigenspace has multiplicity greater than one, or if every vector in it
vanishes at the endpoints.

Our main question is whether the resulting spectral measures have a
unique limit. For a fixed interval we prove this unconditionally
(Theorem~\ref{fixed}). Any lowest eigenfunction restricts the support of
the representing measure. Dividing its Fourier transform at one real
zero then isolates the mass at that point. Connes and van Suijlekom
\cite[Theorem~6.1]{CvS} prove reality of the zeros of the ground state's
Fourier transform under hypotheses including a simple, isolated lowest
eigenvalue with an even eigenfunction. Our uniqueness argument requires
neither simplicity nor a choice of parity.

For growing intervals, assuming the Riemann hypothesis (RH), we prove
convergence of the measures and of resolvent matrix elements
(Theorem~\ref{main}). The finite construction behind both limits uses
the quotient by the entire lowest eigenspace (Proposition~\ref{finite}).
Its endpoint correction is the classical last-moment deficit of the
degenerate Hamburger problem \cite[(1.2)--(1.3)]{Bol}. We identify that
deficit with an orthogonal projection in the Fourier quotient and use
the resulting quadrature to control the measures as the cutoff varies.
For numerical studies of the ground state and conditional convergence
estimates, see Andrews, Connes, and La Gatta \cite{ACL}.

Suzuki \cite[Theorems~1.1 and~1.5]{SuzS} identifies the localized
Weil operator as a Friedrichs extension and studies self-adjoint
extensions of differentiation after shifting the form by a parameter
strictly below its spectral minimum. In the latter construction he
obtains reality of the zeros of a characteristic function without
assuming simplicity of the ground state. Here we shift each finite
section exactly to its minimum, where the form acquires a kernel.

Under RH, Suzuki \cite[Theorems~1.1 and~1.2]{SuzC} proves monotone
convergence of individual positive eigenvalues of a distinguished
extension to the distinct positive ordinates and locally uniform
convergence of normalized entire functions to the corresponding
canonical product. His Fourier approximation \cite[Proposition~6.1]{SuzC}
holds at fixed interval length and approximates reproducing kernels
and characteristic functions. Theorem~\ref{main} instead takes a joint
limit in interval length and Fourier cutoff for the quadrature measures
of the singular finite sections.

Skelly \cite[Theorem~3.8]{Sk} takes a singular limit at the lowest
eigenvalue of the interval operator to obtain a real-rooted
characteristic function from the lowest spectral projection, assuming a
nonzero projected exponential. For the unshifted interval extensions,
under the hypothesis of finitely many off-line zeros, he also obtains
convergence of individual spectral weights to multiplicities and vague
convergence on the real axis \cite[Theorem~1.7(ii), Corollary~5.10]{Sk}.
Our result under RH concerns the measures obtained by shifting each
finite matrix to its own minimum before passing to the limit. It
controls total mass in an isolating interval. We do not assert
convergence of individual weights.

\section{The Weil form on an interval}\label{sec:weil}

Write $H=\log\lambda$ with $\lambda\ge2$, $L=2H$, and $I=[-H,H]$.
Extending functions on $I$ by zero to $\R$, set
\[
 \widehat f(t)=\int_I f(y)e^{ity}\dd y,\qquad
 f^*(y)=\overline{f(-y)},\qquad A_\pm(f)=\widehat f(\mp i/2).
\]
Throughout, inner products are taken to be linear in the second
variable. Let $\psi=\Gamma'/\Gamma$ denote the digamma function and
$\Lambda$ the von Mangoldt function. The Weil quadratic form \cite{Weil}
is given by
\begin{align}
 Q_H(f)&=\frac1{2\pi}\int_{\R}|\widehat f(t)|^2
 \bigl(\Re\psi(1/4+it/2)-\log\pi\bigr)\dd t
 +2\Re\bigl(A_+(f)\overline{A_-(f)}\bigr)\notag\\
 &\hspace{12mm}-2\Re\sum_{2\le n\le e^L}
 \frac{\Lambda(n)}{\sqrt n}(f*f^*)(\log n).\label{weil}
\end{align}
We denote by $Q_H(f,g)$ the associated sesquilinear form, linear in $g$,
so that $Q_H(f)=Q_H(f,f)$. Its form domain consists of all $f\in L^2(I)$
satisfying $\int_{\R}|\widehat f(t)|^2\log(2+|t|)\dd t<\infty$.
For fixed $H$, the last two terms in \eqref{weil} are bounded on
$L^2(I)$. By Stirling's formula, adding a sufficiently large multiple of
$\|f\|_2^2$ yields a closed positive form equivalent to this weighted
Fourier norm. The embedding of the form domain into $L^2(I)$ is
compact: the logarithmic weight controls Fourier tails uniformly on
bounded sets, while restriction of the Fourier transform to a bounded
frequency interval is Hilbert--Schmidt. By the first representation
theorem for closed semibounded forms, the associated self-adjoint
operator has compact resolvent and hence purely discrete spectrum
bounded below; in particular, its lowest eigenvalue is attained by a
nonzero eigenfunction in the form domain. Smooth functions compactly
supported in the interior of $I$ form a core: contracting the support by
a factor $\theta\in[1/2,1]$ tending to $1$ and convolving with a smooth
approximate identity both converge in the weighted norm, by density of
continuous compactly supported functions in weighted Fourier space and
the bound $\log(2+|u|/\theta)\le 2\log(2+|u|)$.

Under RH, Weil's explicit formula expresses $Q_H$ in terms of the
nontrivial zeros $\tfrac12+i\gamma$ of $\zeta(s)$:
\begin{equation}\label{zeros}
 Q_H(f)=\int_{\R}|\widehat f(t)|^2\dd\nu(t),\qquad
 \nu=\sum_{\gamma}m_\gamma\delta_\gamma ,
\end{equation}
where $\gamma$ runs over the distinct ordinates of the nontrivial zeros
and $m_\gamma$ denotes the multiplicity of $\tfrac12+i\gamma$. The
identity extends from the core to the full form domain by completion:
an approximating sequence in the form norm is Cauchy in $L^2(\nu)$ and
converges pointwise in the Fourier variable, since point evaluation of
$\widehat f$ is continuous on $L^2(I)$.

For each integer $N\ge1$, let $E_N\subset L^2(I)$ be the
$(2N+1)$-dimensional trigonometric subspace with orthonormal basis
\[
 V_j(y)=L^{-1/2}(-1)^j e^{-ia_j y},\qquad
 a_j=\frac{2\pi j}{L},\qquad -N\le j\le N.
\]
Let $P_N$ be the orthogonal projection onto $E_N$, let $Q_N$ be the
matrix of $Q_H$ in this basis, set $A=\operatorname{diag}(a_j)$, and put
$\eta=(1,\ldots,1)^\top$. Then $\eta^*f=\sqrt L\,f(H)=\sqrt L\,f(-H)$
for every $f\in E_N$. Direct integration gives
\begin{equation}\label{sinc}
 \widehat V_j(t)=\frac{2\sin(Ht)}{\sqrt L\,(t-a_j)},\qquad
 \widehat V_j(a_j)=(-1)^j\sqrt L .
\end{equation}
In particular, $E_N$ lies in the form domain of $Q_H$.

\begin{lemma}\label{comm}
The real symmetric matrix $Q_N$ satisfies
$[A,Q_N]=b\eta^*-\eta b^*$ for a real vector $b$.
\end{lemma}
\begin{proof}
The polarized form $Q_H(V_j,V_k)$ is real by \eqref{sinc} and
conjugation symmetry, so $Q_N$ is real symmetric. Let
$\V=\ker\eta^*\subset E_N$ be the subspace of functions vanishing at
$\pm H$. For $f,g\in\V$, since $Af=if'$ on $I$, integration by parts
gives $\widehat{Af}(t)=t\widehat f(t)$ with vanishing boundary terms.
It follows that $Q_H(Af,g)=Q_H(f,Ag)$: for the archimedean integral by
multiplication by $t$, for the pole terms by pairing the conjugate
arguments $\mp i/2$, and for the prime-power correlations by integration
by parts on the zero extensions. Hence the skew-symmetric matrix
$C=[A,Q_N]$ vanishes as a bilinear form on $\V\times\V$. Decomposing
$E_N=\C\eta\oplus\V$ and using $C^\top=-C$ yields $C=b\eta^*-\eta b^*$
with $b=C\eta/(\eta^*\eta)$.
\end{proof}

\section{Finite quadrature}\label{sec:quad}

Set $\varepsilon_N=\min\operatorname{spec}Q_N$,
$T=Q_N-\varepsilon_N I$, and $K=\ker T$. Let $\HH=E_N/K$ be the
quotient Hilbert space equipped with the positive definite inner product
$\langle[f],[g]\rangle_{\HH}=f^*Tg$, where $[f]$ denotes the coset of
$f\in E_N$. Write $\HH_0=[\V]\subset\HH$ and let $P_0$ be the orthogonal
projection of $\HH$ onto $\HH_0$.

At any omitted lattice point $a_j$ ($|j|>N$), every transform in
\eqref{sinc} vanishes at that point. To handle all real frequencies
uniformly, define the linear functional $\ell_t\colon E_N\to\C$ by
\[
 \ell_t f=\begin{cases}
 \widehat f'(t) & \text{if } t=a_j,\ |j|>N,\\
 \widehat f(t) & \text{otherwise},
 \end{cases}
\]
where the derivative is with respect to the spectral variable $t$.
On a compact set $K_0\subset[-T,T]$, only ordinary point evaluation
occurs once $a_N>T$.

\begin{proposition}\label{finite}
The rule $D[f]=P_0[Af]$ for $f\in\V$ defines a self-adjoint operator on
$\HH_0$ with simple spectrum. There exists a unique positive discrete
measure $\mu_{H,N}$ supported on the eigenvalues of $D$ such that
\begin{equation}\label{parse}
 Q_H(f)=\varepsilon_N\|f\|_2^2+c_N|\eta^*f|^2+
 \int_{\R}|\ell_t f|^2\dd\mu_{H,N}(t),\qquad f\in E_N.
\end{equation}
If $K\not\subset\V$, then $\HH_0=\HH$ and $c_N=0$. Otherwise,
$c_N=(\eta^*T^+\eta)^{-1}$, where $T^+$ denotes the Moore--Penrose
pseudoinverse of $T$.
\end{proposition}
\begin{proof}
For $k\in K\cap\V$ and $g\in\V$, Lemma~\ref{comm} and $T=Q_N-\varepsilon_N I$
give $(Ak)^*Tg=k^*T(Ag)=0$, showing that $D$ is independent of the
choice of representative in $\V$. The same identity for arbitrary
$f,g\in\V$ shows that $D$ is symmetric, hence self-adjoint on the
finite-dimensional space $\HH_0$.

For the endpoint term, if $K\not\subset\V$ we may choose $k\in K$ with
$\eta^*k=1$; replacing $f$ by $f-(\eta^*f)k\in\V$ leaves $[f]$
unchanged, so $\HH_0=\HH$ and $c_N=0$. If instead $K\subset\V$, then
$\eta\perp K$ lies in the range of $T$, and the vector $[T^+\eta]\in\HH$
represents the functional $[f]\mapsto\eta^*f$, which vanishes on
$\HH_0$. Its squared norm in $\HH$ is $\eta^*T^+\eta$, so the
orthogonal projection onto $\HH_0^\perp$ contributes
$(\eta^*T^+\eta)^{-1}|\eta^*f|^2$ to $f^*Tf$.

Now let $[u]\in\HH_0$ be a unit eigenvector of $D$ with eigenvalue $t$.
Then the linear functional $f\mapsto u^*Tf$ on $E_N$ vanishes on
$(A-t)\V$. Integration by parts gives $\ell_t(Af)=t\,\ell_t f$ for all
$f\in\V$, including at an omitted lattice point by differentiating
$\widehat{Af}(s)=s\widehat f(s)$ and using $\widehat f(a_j)=0$. By
\eqref{sinc}, $\ell_t$ is nonzero on $E_N$ for every $t\in\R$. Since
$A-t$ is injective on $\V$ (if $(A-a_k)f=0$, then $f$ is a multiple of
$V_k$, whence $\eta^*f=0$ forces $f=0$), its image $(A-t)\V$ has
codimension one in $E_N$ and therefore coincides with $\ker\ell_t$.
Consequently $u^*Tf=\alpha\,\ell_t f$ for all $f\in E_N$ and some scalar
$\alpha$. Evaluating at $f=u$ gives $1=\alpha\,\ell_t u$, forcing
$\ell_t u\ne0$ and $u^*Tf=(\ell_t u)^{-1}\ell_t f$. In particular,
evaluating at any $g\in K=\ker T$ yields $\ell_t g=0$ for every
eigenvalue $t$ of $D$, connecting the spectrum of $D$ to the zeros of
the ground-state eigenspace even when $\dim K>1$. Two orthogonal unit
eigenvectors for the same $t$ would yield proportional nonzero
functionals, which is impossible; thus $D$ has simple spectrum.

Let $\{[u_r]\}$ be an orthonormal eigenbasis of $D$ on $\HH_0$ with
distinct eigenvalues $t_r$ and representatives $u_r\in\V$. Summing
$|u_r^*Tf|^2=|\ell_{t_r}u_r|^{-2}|\ell_{t_r}f|^2$ over $r$ yields
\eqref{parse} with mass $|\ell_{t_r}u_r|^{-2}$ at $t_r$. For
uniqueness, evaluating $u_r^*Tf=(\ell_{t_r}u_r)^{-1}\ell_{t_r}f$ at
$f=u_s$ gives the biorthogonality relation
$\ell_{t_r}u_s=(\ell_{t_r}u_r)\delta_{rs}$. For any positive measure
$\mu$ supported on $\operatorname{spec}(D)$ satisfying \eqref{parse},
substituting $f=u_s\in\V$ (so $\eta^*u_s=0$ and $u_s^*Tu_s=1$) gives
$1=\mu(\{t_s\})|\ell_{t_s}u_s|^2$, which uniquely determines every
mass $\mu(\{t_s\})=|\ell_{t_s}u_s|^{-2}$.
\end{proof}

\begin{remark}[An algebraic test of the exceptional cases]
Take $N=1$, $H=\pi$, so $a_j=j$. At the omitted point $t=2$ ordinary
evaluation vanishes on $E_1$, whereas differentiation in \eqref{sinc} gives
\[
 l=\ell_2=\sqrt{2\pi}\,(1/3,1/2,1)
 \quad\text{in the ordered basis }(V_{-1},V_0,V_1).
\]
Consider the model matrix $T_c=l^*l+c\eta\eta^*$ for $c\ge0$.
Since $l(A-2I)=-\sqrt{2\pi}\,\eta^*$, its commutator with $A$
vanishes as a form on $\V\times\V$. For $c>0$ the two rows $l,\eta^*$
are independent, so $\ker T_c=\ker l\cap\V$ has dimension one.
For $c=0$ the kernel is two-dimensional and is not contained in $\V$.
In both cases the image of $\V$ is one-dimensional and
$l(Af)=2lf$ on $\V$, so $D=2I$ there. Thus the measure is $\delta_2$
and the endpoint coefficient is exactly $c$. Ordinary evaluation would
miss the entire mass. This example tests the algebra of the proposition
without asserting that a Weil section realizes these degeneracies.
\end{remark}

\paragraph{Comparison with the nonsingular compression.}
After the change of basis $V_j=(-1)^j\chi_{-j}$ at $a=H$,
Skelly's endpoint functional \cite[Section~7]{Sk} is $\eta^*$.
For the positive definite matrix $T_\delta=T+\delta I$, $\delta>0$,
its representing vector is $T_\delta^{-1}\eta$. The coefficient of
$|\eta^*f|^2$ in the orthogonal complement of $\V$ therefore satisfies
\[
 \lim_{\delta\downarrow0}(\eta^*T_\delta^{-1}\eta)^{-1}=c_N .
\]
Indeed, writing $P_K$ for the Euclidean projection onto $K$, the
denominator is $\delta^{-1}\|P_K\eta\|^2+\eta^*T^+\eta+O(\delta)$
for fixed $H,N$. This gives both cases of Proposition~\ref{finite}.
Skelly's Theorem~1.9 assumes a nonsingular full Gram matrix and two
non-neutrality conditions. At $\delta=0$ the full matrix here is
singular by construction. The scalar limit alone gives no convergence
of the compressed spectra.

\subsection{Relation to the truncated Hamburger moment problem}
Write $f=\sum_{j=-N}^N f_jV_j$ and set
\[
 p(t)=\prod_{j=-N}^N(t-a_j),\qquad
 P_f(t)=\sum_{j=-N}^N f_j\,\frac{p(t)}{t-a_j}.
\]
Because $P_f(a_j)=f_j p'(a_j)$, the map $f\mapsto P_f$ identifies $E_N$
with the polynomials of degree at most $2N$. The leading coefficient
$[t^{2N}]P_f$ equals $\eta^*f$, and $P_{Af}=tP_f-(\eta^*f)p$. On $\V$,
the operator $A$ therefore acts as multiplication by $t$. By
Lemma~\ref{comm}, the Gram matrix of $T$ in the monomial basis has
constant antidiagonals, so it is a singular positive semidefinite Hankel
matrix.

Explicitly, set $b(t)=2\sin(Ht)/(\sqrt L\,p(t))$, removing the
singularities at $a_{-N},\ldots,a_N$; then $\widehat f=bP_f$.
Multiplying each atom of $\mu_{H,N}$ in \eqref{parse} by $|b(t)|^2$ (or
by $|b'(t)|^2$ at an omitted lattice point, where $b$ has a simple zero)
produces a discrete measure matching the moments through degree $4N-1$
exactly, while its $4N$-th moment falls short of the bottom-right entry
by $c_N$, as only the highest monomial contributes to the endpoint term.
This is the scalar case of the last-moment deficit in
\cite[(1.2)--(1.3)]{Bol}.

\section{Convergence of the measures}\label{sec:conv}

\begin{theorem}\label{main}
Assume RH. Let $H\to\infty$ and $N=N(H)\ge H^2$. Then
$\mu_{H,N}\to\nu$ vaguely. In particular, if a bounded open interval
contains a single zero ordinate $\gamma$ in its interior and no
ordinate on its boundary, then the total mass of $\mu_{H,N}$ in that
interval converges to $m_\gamma$. Moreover, for every
$f\in C_c^\infty(\R)$, every $z\in\C\setminus\R$, and $v=P_0[P_N f]$,
\[
 \langle v,(D-z)^{-1}v\rangle_{\HH}\longrightarrow
 \int_{\R}\frac{|\widehat f(t)|^2}{t-z}\dd\nu(t),\qquad
 \|(D-z)^{-1}v\|_{\HH}^2\longrightarrow
 \int_{\R}\frac{|\widehat f(t)|^2}{|t-z|^2}\dd\nu(t).
\]
\end{theorem}

The mass assertion allows several distinct nodes to approach one
ordinate and share its limiting mass. It gives neither a count of such
nodes nor a rate of localization. For instance,
$\delta_{\gamma-1/k}+\delta_{\gamma+1/k}\to 2\delta_\gamma$ vaguely.

The nodes are eigenvalues of compressed differentiation, whereas $Q_N$
represents the original quadratic form on the Fourier section.

We begin with a compactness and limit-identification argument common to
both fixed and growing intervals. For a smooth test function $f$
compactly supported in the interior of $I$, put
$f_N=P_N f-(P_N f)(H)$ on $I$, so that $f_N\in\V$ and $Af_N=P_N(if')$.
For fixed $H$, the Fourier series of $f$ converges with all derivatives.
For growing $H$, the $j$-th Fourier coefficient of $f$ is
$(-1)^j\widehat f(a_j)/\sqrt L$. For $r\in\{0,1,2\}$ and any $b>r+1$,
integral comparison yields
\begin{equation}\label{tail}
 \|(P_N f-f)^{(r)}\|_{\infty,I}
 \le \frac{C_{f,b}}{L}\sum_{|j|>N}(1+|a_j|)^{r-b}
 \ll_{f,b}(1+a_N)^{r+1-b}.
\end{equation}
Since $f(H)=0$, the constant $(P_N f)(H)$ subtracted from $P_N f$
obeys the $r=0$ bound in \eqref{tail}.

To control the mass on compact sets, fix $T>0$ and choose a nonnegative
test $f\in C_c^\infty(\R)$ of integral $1$ supported in
$|y|<\min(H_0/2,1/(2+2T))$ (where $H_0$ is the initial half-length),
held fixed as $H$ grows. Then
\[
 |\widehat f(t)-1|\le |t|\int_{\R}|y|f(y)\dd y\le \frac12
 \qquad (|t|\le T).
\]
Once $a_N>T$, the endpoint correction and omitted Fourier tail together
satisfy
\[
 \sup_{|t|\le T}|\ell_t f_N-\widehat f(t)|
 \le 2L\|P_N f-f\|_{\infty,I}=o(1)
\]
by \eqref{tail}, since $a_N\ge\pi H$ in the growing-interval regime.
Hence $|\ell_t f_N|\ge 1/4$ on $[-T,T]$ for all sufficiently large $N$.

Now suppose $\varepsilon_N\to\varepsilon$ and that, for every smooth
test $f$ compactly supported in the interior of $I$, $Q_H(f_N)\to Q_H(f)$
and $Q_H(Af_N)$ remains bounded (note that $Q_H(f)$ is independent of
$H$ once $I$ contains the support of $f$). By \eqref{parse} and the
lower bound above, the masses $\mu_{H,N}([-T,T])$ are uniformly bounded
for each $T>0$, so every sequence admits a vaguely convergent
subsequence. Moreover, $\ell_t(Af_N)=t\,\ell_t f_N$ and $c_N|\eta^*(Af_N)|^2\ge0$
give the uniform tail estimate
\[
 \int_{|t|>T}|\ell_t f_N|^2\dd\mu_{H,N}(t)
 \le T^{-2}\bigl(Q_H(Af_N)-\varepsilon_N\|Af_N\|_2^2\bigr),
\]
where $\|Af_N\|_2=\|P_N(if')\|_2\le\|f'\|_2$ is uniformly bounded.
Along any subsequence with vague limit $\mu$, the finite measures
$|\ell_t f_N|^2\dd\mu_{H,N}$ therefore converge weakly to
$|\widehat f|^2\dd\mu$, and passing to the limit in \eqref{parse} gives
\begin{equation}\label{limit}
 \int_{\R}|\widehat f(t)|^2\dd\mu(t)=Q_H(f)-\varepsilon\|f\|_2^2 .
\end{equation}

\begin{theorem}\label{fixed}
For fixed $H$, without assuming RH, the measures $\mu_{H,N}$ converge
vaguely to the unique positive Radon measure $\mu$ satisfying
\eqref{limit} on the form domain of $Q_H$, where $\varepsilon$ is the
lowest eigenvalue of the self-adjoint operator associated with $Q_H$.
\end{theorem}
\begin{proof}
For any $u\in C^1(I)$, integration by parts gives
$|\widehat u(t)|\le C_H\|u\|_{C^1(I)}/(1+|t|)$, so $f_N\to f$ and
$Af_N\to if'$ in the form norm. The core property and the variational
principle imply $\varepsilon_N\downarrow\varepsilon$. Equation
\eqref{limit} extends from the core to the full form domain by
approximation: the Fourier transforms of an approximating sequence are
Cauchy in $L^2(\mu)$ and converge uniformly on compact sets to the
transform of the limit.

To prove uniqueness, pick any nonzero lowest eigenfunction $g$ of $Q_H$.
By \eqref{limit}, every representing measure $\mu$ is supported on the
real zeros of the entire function $\widehat g$, which form a discrete
set. At any such zero $t_0$ of multiplicity $r\ge1$, define $h$ by
$\widehat h(t)=\widehat g(t)/(t-t_0)^r$. Each division is justified by
noting that for any $u$ with $\widehat u(t_0)=0$, the function
\[
 v(y)=-ie^{-it_0 y}\int_{-H}^y e^{it_0 x}u(x)\dd x
\]
belongs to $H^1_0(I)$ and satisfies $iv'-t_0 v=u$. Its zero extension
belongs to $H^1(\R)$, so $(1+t^2)|\widehat v(t)|^2\in L^1(\R)$ and
hence $v$ lies in the form domain of $Q_H$. Iterating $r$ times
places $h$ in the form domain, with $\widehat h(t_0)\ne0$ and
$\widehat h$ vanishing at every other real zero of $\widehat g$.
Applying \eqref{limit} to $h$ gives
\[
 \mu(\{t_0\})=\frac{Q_H(h)-\varepsilon\|h\|_2^2}{|\widehat h(t_0)|^2},
\]
which uniquely determines every atom of $\mu$ (including zero masses),
regardless of the multiplicity of $\varepsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For $H\ge1$, the integration-by-parts bound above holds with
$C_H\ll 1+H$. Combining this with the classical local zero count
$\nu([t,t+1])\ll\log(2+|t|)$ and \eqref{zeros} gives
$Q_H(u)\ll(1+H)^2\|u\|_{C^1(I)}^2$. For example, taking $b=6$ in
\eqref{tail} bounds the $C^1$ errors for $f_N-f$ and $Af_N-if'$
by $O_f((1+a_N)^{-3})$. Since $N\ge H^2$ gives $a_N\ge\pi H$,
even after multiplication by $1+H$ these errors tend to zero.
This verifies the convergence and boundedness hypotheses above by
\eqref{zeros}, and also gives $Q_H(P_N f-f_N)=o(1)$.
The cutoff condition is sufficient and we make no claim of optimality.

By \eqref{zeros}, $\varepsilon_N\ge0$. To show $\varepsilon_N\to0$, fix
a nonzero $\phi\in C_c^\infty(\R)$, choose $t_0\notin\operatorname{supp}\nu$,
and set $g_R(y)=R^{-1/2}e^{-it_0 y}\phi(y/R)$. Projecting $g_R$ onto
$E_N$ and letting $H\to\infty$ for fixed $R$ gives
\[
 \limsup_{H\to\infty}\varepsilon_N
 \le \|\phi\|_2^{-2}\int_{\R} R|\widehat\phi(R(t-t_0))|^2\dd\nu(t).
\]
As $R\to\infty$, the right-hand side tends to $0$ by rapid decay of
$\widehat\phi$, positivity of $\operatorname{dist}(t_0,\operatorname{supp}\nu)$,
and the local zero count. Thus $\varepsilon_N\to0$.

Consequently \eqref{limit} holds with $\varepsilon=0$ for every
$f\in C_c^\infty(\R)$. Polarizing \eqref{limit} with $f$ and its
translates $f(\cdot-x)$ ($x\in\R$) shows that the finite measures
$|\widehat f|^2\mu$ and $|\widehat f|^2\nu$ have identical Fourier
transforms and hence coincide. Choosing $f$ as in the compactness lower
bound on each compact interval yields $\mu=\nu$. Vague convergence
immediately implies the mass limit on bounded open intervals whose
endpoints avoid $\operatorname{supp}\nu$. Finally, by the proof of
Proposition~\ref{finite}, the spectral measure of $[f_N]$ for $D$ is
$|\ell_t f_N|^2\dd\mu_{H,N}$. Its weak convergence yields both resolvent
limits, since $(t-z)^{-1}$ and $|t-z|^{-2}$ are bounded and continuous
on $\R$. Replacing $[f_N]$ by $v=P_0[P_N f]$ changes the vector in quotient norm by
$o(1)$, because $Q_H(P_N f-f_N)=o(1)$, $\varepsilon_N\ge0$, and $P_0$
is contractive. Since $D$ is self-adjoint on $\HH_0$, the uniform
resolvent bound $\|(D-z)^{-1}\|_{\HH_0\to\HH_0}\le|\Im z|^{-1}$ and
the boundedness of $\|[f_N]\|_{\HH}$ ensure that both resolvent limits
are unchanged when $[f_N]$ is replaced by $v$.
\end{proof}

\begin{remark}[Spectral weights in Suzuki's construction]
The product in \cite[Theorem~1.2]{SuzC} records distinct ordinates.
Multiplicity already enters the global norm in \cite[(2.3)]{SuzC}.
In fact, a related weighted limit follows from Suzuki's inverse
compression. In his notation, assume RH and let $C=D_{\pi/2}^{-1}$
on the global Weil space. By \cite[Theorem~3.3 and (4.1)]{SuzC},
\[
  j_a D_{a,\pi}^{-1}j_a^*=\Pi_a C\Pi_a\longrightarrow C
  \quad\text{in Hilbert--Schmidt norm}.
\]
For $h\in C_c(\R)$ put $k(x)=h(1/x)$ for $x\ne0$ and $k(0)=0$.
Continuity at zero lets us apply continuous functional calculus on a
common compact spectral interval. Since $k(0)=0$, the zero summand on
the orthogonal complement contributes nothing. Thus for a fixed smooth
compactly supported $f$, identified with its isometric image once
$\operatorname{supp} f\subset(-a,a)$, we obtain
\[
 \lim_{a\to\infty}\langle f,h(D_{a,\pi})f\rangle_a
 =\sum_\gamma m_\gamma h(\gamma)|\widehat f(\gamma)|^2
\]
using our inner product convention and the diagonal realization in
\cite[(2.8), (2.13)]{SuzC}. In particular, for a bounded open interval
isolating $\gamma$ with endpoints outside the zero set, the spectral
mass of $f$ tends to $m_\gamma|\widehat f(\gamma)|^2$ by approximation
from above and below. Choosing $\widehat f(\gamma)=1$ recovers
$m_\gamma$ in this setting too. Compare the individual weight limit in
\cite[Section~5.5]{Sk}. This argument concerns the unshifted
interval extensions under RH. Our proof obtains the weights from
finite quotient quadrature with $N\ge H^2$ and also treats the
fixed-interval limit at the spectral minimum without RH.
\end{remark}

\section{Compression without the spectral shift}\label{sec:unshifted}

In Proposition~\ref{finite}, subtracting $\varepsilon_N$ guarantees that
$T$ is positive semidefinite before passing to the quotient. To test the
role of this shift, we consider the unshifted compression of $Q_N$ and
$Q_N A$ to $\V=\ker\eta^*$.

\begin{proposition}\label{unshifted}
Let the columns of $U$ form a basis of $\V$, and set $G=U^*Q_NU$ and
$B=U^*Q_NAU$. If $G$ is invertible, then $G^{-1}B$ is self-adjoint for
the Hermitian form with matrix $G$. If $G$ is positive definite, then
every eigenvalue of the pencil $B-tG$ is real.
\end{proposition}
\begin{proof}
Lemma~\ref{comm} gives $B=B^*$, whence $(G^{-1}B)^*G=B^*=B=G(G^{-1}B)$.
When $G>0$, $G^{-1}B$ is similar to the Hermitian matrix
$G^{-1/2}BG^{-1/2}$, so its spectrum is real.
\end{proof}

At zero shift, whenever the hypotheses of \cite[Theorem~1.9]{Sk}
hold, this pencil represents Skelly's finite compression: the coordinates
$y$ of the projection of $AUx$ onto $\V$ satisfy $Gy=Bx$. Here $G$
is the restricted Gram matrix, whereas the full Gram matrix in that
reference corresponds to $Q_N$. The two negative indices can differ.

\section{Numerical experiments}\label{sec:num}

To illustrate Proposition~\ref{unshifted} numerically, we compare the
full prime sum in \eqref{weil} with the modified form obtained by
deleting the terms $n=2^k$, keeping the pole and archimedean terms
unchanged. This experiment concerns the finite pencil alone; we draw no
conclusion about zeros of a modified zeta function.

For $L=\log 13$, we take the basis $e_j-e_N$ ($-N\le j<N$) of $\V$. Let
$C_{jk}(x)$ be the average of $(V_j*V_k^*)(x)$ and $(V_j*V_k^*)(-x)$. On
$[0,L]$, we have $C_{jj}(x)=(1-x/L)\cos(a_jx)$ and
$C_{jk}(x)=(\sin(a_kx)-\sin(a_jx))/(L(a_j-a_k))$ for $j\ne k$. The
integral representation of the digamma function yields the archimedean
matrix entry
\[
 -(\gamma_{\rm E}+\log\pi+\log(1-e^{-2L}))\delta_{jk}
 +2\int_0^L\frac{e^{-2x}\delta_{jk}-e^{-x/2}C_{jk}(x)}
 {1-e^{-2x}}\dd x ,
\]
where $\gamma_{\rm E}$ is Euler's constant and the logarithmic
correction accounts for $x>L$, where $C_{jk}(x)=0$.

\begin{table}[ht]
\centering
\caption{Unshifted pencils for $L=\log 13$. The index counts negative
eigenvalues of $G$. We count one conjugate pair for each eigenvalue with
imaginary part greater than $10^{-12}$ and report smaller magnitudes as
zero.}
\label{data}
\begin{tabular}{rlrrr}
\toprule
$N$ & Prime sum & Index & Pairs & $\max|\Im t|$\\
\midrule
4 & Full & 0 & 0 & 0\\
4 & Without powers of two & 5 & 1 & 0.57693101\\
8 & Full & 0 & 0 & 0\\
8 & Without powers of two & 7 & 1 & 0.66818987\\
12 & Full & 0 & 0 & 0\\
12 & Without powers of two & 9 & 3 & 0.71424274\\
\bottomrule
\end{tabular}
\end{table}

We obtained the same rounded entries in Table~\ref{data} at 40 and 65
decimal digits in \texttt{mpmath}. These are numerical observations.

\section*{Computational data and formalization}
The accompanying computational supplement
provides \texttt{check\_weil\_matrices.py} together with the archived
data file \texttt{weil\_matrices.json} (SHA-256 prefix
\texttt{c159b23bc85ac30a}), which reproduce Table~\ref{data}. A standalone Lean~4 formalization in
\texttt{lean/} (\texttt{FiniteWeil/Proofs.lean}) checks algebraic
implications used in Lemma~\ref{comm} and Propositions~\ref{finite}
and~\ref{unshifted}, as well as the Hankel antidiagonal identity.
For example, given the proportionality of the eigenfunctionals to
$\ell_t$, it rules out two orthogonal unit eigenvectors at the same
node. The analytic derivation of this proportionality and the
convergence arguments in Section~\ref{sec:conv} are proved in the text.

\section*{Use of artificial intelligence}
The author used OpenAI and Google AI tools to draft and revise the
manuscript, to develop the code for the numerical examples in
Section~\ref{sec:num}, and to formalize the Lean~4 proofs.

\end{document}